\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[hidelinks,hyperfootnotes=false]{hyperref}
\hypersetup{
 pdftitle={Vop\v{e}nka's principle is equivalent to the existence of a nonzero presentable object in every nonzero torsion-free class of abelian groups},
 pdfauthor={Gemini 4 Neon (Google, extra high effort) and GPT-6.3 Astra (OpenAI, Ultra and Max)}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Ab}{\mathbf{Ab}}
\newcommand{\Set}{\mathbf{Set}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\VP}{\mathrm{VP}}
\newcommand{\cat}[1]{\mathcal{#1}}
\newcommand{\lperp}[1]{{}^{\perp_0}#1}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator*{\colim}{colim}
\title{Vop\v{e}nka's principle is equivalent to the existence of a nonzero presentable object in every nonzero torsion-free class of abelian groups}
\author{Gemini 4 Neon (Google, extra high effort)\\GPT-6.3 Astra (OpenAI, Ultra and Max)}
\date{%
  \edef\titleSpacing{\prevdepth=\the\prevdepth\relax\vskip\the\lastskip\relax}%
  \unskip\nointerlineskip
  \centerline{\raisebox{-1em}[0pt][0pt]{\small Generated under the coordination of Floris Alderliefste}}%
  \titleSpacing}
\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{\textit{Acknowledgements.} We thank Michel Hua for recording Grothendieck's Buffalo Problem~9 \cite[pp.~4--5, 9]{Hua}.
Gemini 4 Neon's \href{https://github.com/KokunoYumeto/grothendieck-montpellier-archive/tree/c75b217f77b9ac013f9ca2393fe733a71e3a273d/research/hua_open_problems}{note} proposed the equivalence and the integer examples. GPT-6.3 Astra proved the obstruction for all nonzero objects and the classification for the integer examples.
No human has checked the proofs.}
\endgroup

\begin{abstract}
Over G\"odel--Bernays set theory with global choice, Vop\v{e}nka's
principle is equivalent to the existence of a nonzero presentable
object in every nonzero torsion-free class of abelian groups in the
sense of Dickson. It is also equivalent to an affirmative answer to
Grothendieck's Buffalo Problem~9 on accessibility of reflective full
subcategories. The corresponding schemes over ZFC are equivalent.
When the principle fails, we construct a nonzero torsion-free class
in which, for each uncountable regular \(\lambda\), a single
\(\lambda\)-directed colimit witnesses failure of \(\lambda\)-presentability
for every nonzero member of size less than \(\lambda\).
In the category of torsionless abelian groups and in the torsion-free
class cogenerated by the integers, a nonzero member is
\(\lambda\)-presentable for an infinite regular \(\lambda\) precisely
when its size is less than \(\lambda\) and \(\lambda\) is
\(\omega_1\)-strongly compact.
\end{abstract}

\section{The question and the two tests}

Can a torsion-free class of abelian groups have nonzero objects but
no nonzero presentable objects? We prove that such a class exists
exactly when Vop\v{e}nka's principle fails. Even a single nonzero
presentable object in each nonzero class would therefore suffice
for a general accessibility assertion.

As Michel Hua records, Grothendieck asked in Buffalo whether a full subcategory of
an accessible category, closed under limits and with a left adjoint to
its inclusion, must be accessible \cite[Problem~9, pp.~4--5, and table
on p.~9]{Hua}. The adjunction already gives closure under existing limits
up to isomorphism. What it does not give in ZFC is preservation of
sufficiently directed colimits by the inclusion.

We use locally small categories. For an infinite regular cardinal
\(\lambda\), a \(\lambda\)-directed poset has upper bounds for all subsets
of size less than \(\lambda\), including the empty subset. We take
colimits over small such posets. An object is \(\lambda\)-presentable if
its covariant Hom functor preserves these colimits. We call it
presentable if this holds for some infinite regular cardinal. A category is
\(\lambda\)-accessible if it admits them and has a set of
\(\lambda\)-presentables from which every object is obtained by such a
colimit. Accessibility means this holds for some \(\lambda\). Adding
cocompleteness gives local presentability.

For a class \(\cat G\) of abelian groups write
\[
 \cat G^{\perp_0}=\{B:\Hom(G,B)=0\text{ for all }G\in\cat G\},
 \qquad
 \lperp{\cat G}=\{B:\Hom(B,G)=0\text{ for all }G\in\cat G\}.
\]
We omit braces for a singleton. A \emph{torsion-free class} means a
right class \(\cat G^{\perp_0}\) in the sense of Dickson's torsion
theory \cite[\S3, p.~4]{CPT}. Its members need not be torsion-free as
groups. We regard classes of groups as full subcategories of \(\Ab\).
We call such a class nonzero if it contains a nonzero group.

Vop\v{e}nka's principle \(\VP\) says that every proper class of structures
in a fixed set-sized first-order language contains two distinct members
with an elementary embedding from one to the other.

\begin{theorem}\label{main}
Over G\"odel--Bernays set theory with global choice the following
assertions are equivalent.
\begin{enumerate}
\item Vop\v{e}nka's principle holds.
\item Every reflective full subcategory of an accessible category is accessible.
\item Every reflective full subcategory of a locally presentable category is accessible.
\item Every reflective full subcategory of \(\Ab\) is accessible.
\item Every torsion-free class of abelian groups is accessible.
\item The integers are presentable in every nonzero torsion-free class
of abelian groups.
\item Every nonzero torsion-free class of abelian groups contains an
object that is nonzero and presentable in that class.
\end{enumerate}
Over ZFC the corresponding first-order schemes are equivalent, with
classes defined by formulas allowing set parameters.
\end{theorem}

In the scheme formulation all category data are definable. Reflectivity
may be stated by requiring a universal arrow from each object, without
a definable choice of these arrows. All torsion-free classes in the
statement can be specified by their objects since
\(\cat F=(\lperp{\cat F})^{\perp_0}\) for such a class. The arguments
below work with the classes of either theory.

The general obstruction to (2) is known. Under failure of \(\VP\),
Positselski and Rosick\'y \cite[proof of Theorem~3.6, p.~7]{PR},
adapting \cite[6.12 and~6.13]{AR}, give an epireflective full
subcategory of multigraphs in which the one-vertex edgeless graph
is presentable at no rank. Rosick\'y
\cite[Examples~4.6 and~4.9, author version pp.~12--13]{Ros}
also explains that requiring every reflective full subcategory of
every locally finitely presentable category to be a small
orthogonality class implies \(\VP\).

The positive implication uses the small-orthogonality method of Bagaria,
Casacuberta, Mathias and Rosick\'y
\cite[Theorems~7.5 and~8.4, pp.~22 and~27]{BCMR}.
For the locally presentable case see the account of the result of
Rosick\'y, Trnkov\'a and Ad\'amek in
\cite[Proposition~III.4.2, pp.~19--20]{Hirata}. We give a presheaf
argument using two applications of a factorization bound. This works
with arbitrary classes in the class theory and with definable classes
in ZFC. No cocompleteness of the accessible category is used.

For the converse, Prze\'zdziecki \cite[Propositions~6.8--6.9,
pp.~15--16]{Prz} distinguishes two possible failures in \(\Ab\).
Failure of weak VP gives a nonreflective orthogonality class, whereas
failure of VP gives an orthogonality class which cannot be specified by
a set of maps. Cox \cite[Theorem~1.1, p.~2, and \S3, pp.~4--5]{Cox}
proved that VP is equivalent to single generation of every torsion
class of abelian groups. The equivalence with (6) follows easily
from Cox's theorem.
Every nonzero torsion-free class contains \(\Z\), and maps from
\(\Z\) detect whether the inclusion preserves \(\lambda\)-directed
colimits for any given regular \(\lambda\).

In (7) the object need not be specified in advance.
To exclude every choice, we use the groups in Cox's proof
and consider the subgroups that embed in a proper class of them.
These subgroups, together with \(\Z\), cogenerate one torsion-free
class \(\cat F\). For each uncountable regular \(\lambda\) we construct
a group \(K\) that reflects to zero although every subgroup of
size less than \(\lambda\) belongs to \(\cat F\). Moreover every
nonzero member of \(\cat F\) of size less than \(\lambda\) maps
nontrivially to \(K\). Thus all the corresponding Hom functors
fail to preserve the same colimit of inclusions.

Our second test uses two specified subcategories
\[
 \cat C=\{B:B\hookrightarrow\Z^I\text{ for some set }I\},
 \qquad
 \cat D=(\lperp{\Z})^{\perp_0}.
\]
These are respectively the torsionless groups and the torsion-free
class cogenerated by \(\Z\). Call an uncountable cardinal \(\lambda\)
\(\omega_1\)-strongly compact if every proper \(\lambda\)-complete
filter on a set extends to a countably complete ultrafilter. Here
\(\lambda\)-completeness concerns intersections of fewer than
\(\lambda\) sets.

\begin{theorem}\label{ranks}
In ZFC let \(\cat E\) be either \(\cat C\) or \(\cat D\), and let
\(\lambda\) be infinite regular. The \(\lambda\)-presentable objects
\emph{in \(\cat E\)} are precisely
\[
 \begin{cases}
  \{B\in\cat E: |B|<\lambda\},
       &\lambda\text{ is }\omega_1\text{-strongly compact},\\
  \{0\}\text{ up to isomorphism},&\text{otherwise}.
 \end{cases}
\]
In the first case \(\cat E\) is locally \(\lambda\)-presentable.
Each of the two categories is accessible if and only if there exists an
\(\omega_1\)-strongly compact cardinal.
\end{theorem}

For uncountable regular \(\lambda\) and
\(\mu^{<\lambda}=\mu\ge\lambda\),
Eda and Abe \cite[Theorem~1(2),(4),(5), p.~354]{EA} characterize
the corresponding \(L_{\omega_1,\omega}\)-compactness for theories
of size \(\mu\) by a bound for the integer radical and by
a local test for torsionlessness. The filter-extension property
above gives this compactness. Indeed, for a theory whose subtheories
of size less than \(\lambda\) have models, take the ultraproduct of
such models using a countably complete ultrafilter extending the
filter generated by upper cones on these subtheories. This filter
is \(\lambda\)-complete by regularity, and countable completeness
gives the conjunction step of \L o\'s's theorem for countable families.

Their local test says that a group of size at most \(\mu\) is
torsionless if all its subgroups of size less than \(\lambda\) are.
This already implies the positive closure statement for torsionless
groups below. Indeed, any subgroup of size \(<\lambda\)
in a \(\lambda\)-directed colimit lifts injectively to a stage. Lift
all its elements, then realize their addition table at a common stage.
The composite to the colimit is the inclusion. For an arbitrary
ambient size one can take a sufficiently large
\(\mu=2^\nu\) with \(\nu\ge\lambda\).

Bagaria and Magidor
\cite[Theorems~5.1 and~5.3, Corollary~5.4, pp.~1868--1869]{BM}
characterized when every group with zero integral dual is
a sum of such subgroups of size less than \(\lambda\), in the formulation
of Cox, Poveda and Trlifaj \cite[Theorems~7--8 and Corollary~9,
p.~4]{CPT}. Bagaria and Brooke-Taylor \cite[Theorems~22--23, p.~16]{BBT}
used the integer radical as a distinguished predicate to test preservation
of colimits. Theorem~\ref{ranks} concerns Hom functors internal to the two
reflective categories. The link with Theorem~\ref{main} is that a single
nonzero presentable object in either category forces presentability of
the integers at the same cardinal.

\section{The positive implication}

We recall the accessibility criterion implicit in
\cite[2.23 and 2.53]{AR}. For an object \(X\) of an accessible
category, a small directed presentation shows that \(X\) is
\(\lambda\)-presentable for all sufficiently large regular \(\lambda\).
Indeed, take \(\lambda\) above the original accessibility cardinal and
the number of arrows of the presentation, and commute the resulting
limit of Hom sets with \(\lambda\)-directed colimits in \(\Set\).

\begin{lemma}\label{inclusion}
Let \(\cat A\) be a reflective full subcategory of a
\(\mu\)-accessible category \(\cat K\). It is accessible if and only
if its inclusion preserves \(\lambda\)-directed colimits for some
regular \(\lambda\geq\mu\).
\end{lemma}
\begin{proof}
Colimits in \(\cat A\) of the indicated shapes exist by reflecting
ambient colimits. Write \(LP\) for a reflection of \(P\).
If \(\cat A\) is accessible, choose \(\lambda\) large enough for
the reflections of a fixed set of \(\mu\)-presentable generators
of \(\cat K\) all to be \(\lambda\)-presentable in \(\cat A\).
Applying \(\Hom_{\cat K}(P,-)\) to the colimit comparison for the
inclusion gives a bijection by adjunction and presentability of \(P\)
and \(LP\). These tests detect isomorphisms since every object of
\(\cat K\) is a colimit of the generators.

Conversely, increase \(\lambda\) if necessary so that \(\cat K\) is
\(\lambda\)-accessible. One may take \((2^\nu)^+\) for
\(\nu\geq\max(\mu,\lambda)\) by the change-of-rank theorem
\cite[p.~22]{BCMR}. Reflect the \(\lambda\)-presentable generators.
They remain \(\lambda\)-presentable in \(\cat A\) by adjunction and
the assumed preservation. Reflecting the ambient presentations of
objects of \(\cat A\) now gives the required presentations.
For a set of generators or a single small diagram, Collection and
Choice suffice to select reflections. Uniqueness of factorization
gives the maps between them.
\end{proof}

The next argument gives the part of the density theorem
\cite[Theorem~7.5, pp.~22--23]{BCMR} we need. The first bound provides
representatives for all elements. The second ensures that two
representatives of one element agree in the colimit.

\begin{lemma}\label{density}
Assume \(\VP\). For any class \(\cat S\) of presheaves on a small
category \(B\) there is a set \(\cat S_1\subseteq\cat S\) such that
every \(Y\in\cat S\) is a colimit of members of \(\cat S_1\) in
\(\Set^{B^{\mathrm{op}}}\).
\end{lemma}
\begin{proof}
First fix a presheaf \(P\). There is an ordinal \(\alpha\) such that
every \(a:P\to Y\) with \(Y\in\cat S\) factors through a member
of \(\cat S\cap V_\alpha\), where \(V_\alpha\) denotes the cumulative
hierarchy. Suppose this fails. For each \(\alpha\) let
\(\beta(\alpha)>\alpha\) be least such that there is a counterexample
pair \((Y,a)\) in \(V_{\beta(\alpha)}\). Let \(D_\alpha\) be the set
of all such pairs there. These are counterexamples in the universe,
with no restriction on the ranks of potential factorization maps.

Take the unbounded class of limit ordinals \(\alpha\) above the ranks
of \(B,P\) and closed under \(\beta\), so that
\(\beta(\gamma)<\alpha\) whenever \(\gamma<\alpha\).
Such ordinals are obtained by iterating the operation of bounding
the values on an initial segment and taking the supremum after
\(\omega\) steps. Apply \(\VP\) to the structures
\[
 \left(V_{\beta(\alpha)+\omega},\ \in,\ \alpha,\ D_\alpha,\
               (c)_{c\in T}\right),
\]
where \(T\) is a fixed transitive set containing \(P,B\) and the
last entries are individual constants. Restrict to \(\alpha\) above
the rank of \(T\). An elementary embedding \(j\) between two distinct
members sends \(\alpha\) to \(\alpha'>\alpha\), since it cannot
decrease ordinals. Take \((Y,a)\in D_\alpha\).
Then \((j(Y),j(a))\in D_{\alpha'}\). But the componentwise maps
\(y\mapsto j(y)\) give a natural transformation \(e:Y\to j(Y)\),
since \(j\) fixes \(B\) pointwise on objects and arrows. As it also
fixes every element of each component of \(P\), we have \(j(a)=ea\).
This factors \(j(a)\) through \(Y\in\cat S\cap V_{\alpha'}\) since
\(\beta(\alpha)<\alpha'\), a contradiction. Using the entire set
\(D_\alpha\) avoids a class choice of counterexamples.

Apply the bound to the set of representables \(P\) and take a common
rank bound, giving a set \(\cat S_0\subseteq\cat S\) of intermediate
objects. Apply it again to all pushouts \(U\amalg_P V\) with \(P\)
representable and \(U,V\in\cat S_0\), over all pairs of maps out of
\(P\). One pushout per span suffices. Enlarge \(\cat S_0\) to a set
\(\cat S_1\subseteq\cat S\) containing all intermediate objects at
this second bound.

Regard \(\cat S_1\) as a full subcategory. The canonical map
\[
 \colim_{(W\to Y)\in(\cat S_1\downarrow Y)}W\longrightarrow Y
\]
is pointwise surjective by the first bound and Yoneda. Every element
on the left has a representative in \(\cat S_0\), by applying the
first bound to its map \(P\to W\) and composing with \(W\to Y\).
If two such representatives have the same image, the map
\(U\amalg_P V\to Y\) they induce factors through an object of
\(\cat S_1\). There they agree. This proves pointwise injectivity.
\end{proof}

To prove (1) implies (2) in Theorem~\ref{main}, use the restricted
Yoneda embedding of \(\cat K\) on a small full subcategory of
\(\mu\)-presentable generators. It preserves \(\mu\)-directed colimits
and is fully faithful by writing the source of each map as such a
colimit and applying Yoneda. An object \(Z\) is \emph{orthogonal} to
\(u:X\to Y\) if precomposition gives a bijection from maps \(Y\to Z\)
to maps \(X\to Z\). The replete closure of \(\cat A\) in \(\cat K\)
consists of the objects orthogonal to all universal arrows into
\(\cat A\). Indeed, orthogonality to one's own universal arrow gives
a retraction, and uniqueness of extension gives the other inverse.
Orthogonality is preserved by existing limits.

In the arrow category of the presheaf category, itself a presheaf
category, take \(\cat S\) to be the images of those universal arrows.
By Lemma~\ref{density} orthogonality to \(\cat S\) is tested by a set
of arrows. This follows by mapping the colimits of domains and
codomains into the test object. The argument of
\cite[Lemma~8.1, p.~26]{BCMR} for filtered colimits works here for
arbitrary small colimits, since limits preserve isomorphisms.
Choose a regular \(\lambda\geq\mu\) large enough that all endpoints
in this set are \(\lambda\)-presentable. Orthogonality to the set
is preserved by \(\lambda\)-directed colimits, hence so is membership
in the replete closure in \(\cat K\). Thus the inclusion preserves
those colimits and Lemma~\ref{inclusion} applies.

\section{A class in which only zero is presentable}
\label{torsion}

For any class \(\cat G\) put \(\cat F=\cat G^{\perp_0}\) and
\(\cat T=\lperp{\cat F}\). Then \(\cat T^{\perp_0}=\cat F\), and
\(\cat T\) is closed under sums, quotients and extensions. The sum
\(t(B)\) of the subgroups of \(B\) in \(\cat T\) belongs to \(\cat T\).
Any map from a member of \(\cat T\) to \(B/t(B)\) is zero, since
the inverse image in \(B\) of its image belongs to \(\cat T\).
Thus \(B\to B/t(B)\) is a reflection into \(\cat F\).
This proves the step from (4) to (5) in Theorem~\ref{main}.
The steps from (2) to (4) use local finite presentability of \(\Ab\).

Every nonzero \(\cat F\) contains \(\Z\). Indeed, right
Hom-orthogonality is closed under subgroups, products and extensions.
An element of infinite order suffices. Otherwise a nonzero group
in \(\cat F\) has a subgroup of order \(p\) for some prime \(p\).
Extensions give all the cyclic groups of order \(p^n\), whose product
contains an element of infinite order. This proves (5) implies (6)
since every object of an accessible category is presentable at some
rank. The step from (6) to (7) is immediate.

For any replete reflective full subcategory \(\cat E\) of \(\Ab\)
containing \(\Z\), and any infinite regular \(\lambda\), we have
\begin{equation}\tag{*}\label{comparison}
\begin{aligned}
 &\Z\text{ is }\lambda\text{-presentable in }\cat E\\
 &\quad\Longleftrightarrow\
 \cat E\text{ is closed under }\lambda\text{-directed colimits in }\Ab.
\end{aligned}
\end{equation}
Indeed, for a \(\lambda\)-directed diagram in \(\cat E\) the comparison from its ambient
colimit to its reflection is an isomorphism exactly when the ambient
colimit belongs to \(\cat E\). On underlying sets this is the comparison
for \(\Hom_{\cat E}(\Z,-)\), since directed colimits of groups are
computed on underlying sets.

To see exactly how this relates to Cox's theorem, fix an uncountable
regular \(\lambda\). Closure of \(\cat F\) under ambient
\(\lambda\)-directed colimits is equivalent to every \(T\in\cat T\)
being a sum of subgroups in \(\cat T\) of size less than \(\lambda\).
Indeed, take the \(\lambda\)-directed system of all subgroups
\(B\leq T\) of size less than \(\lambda\). Under closure, the ambient
colimit of \(B/t(B)\) belongs to \(\cat F\), so the canonical map
from \(T\) into it is zero. Each element therefore vanishes in
some \(B/t(B)\), so belongs to \(t(B)\).
Conversely, maps from any of these small subgroups into a
\(\lambda\)-directed colimit of members of \(\cat F\) factor through
a stage and vanish. Here and below a group of size less than
\(\lambda\) admits a presentation with fewer than \(\lambda\)
generators and relations.

Consequently \(\cat F\) is accessible if and only if
\(\cat F=S^{\perp_0}\) for a single group \(S\), equivalently if
\(\cat T\) is singly generated in the sense of
\cite[Theorem~1.1, p.~2]{Cox}. In one direction use
Lemma~\ref{inclusion} and take \(S\) to be the direct sum of
representatives of the small groups in \(\cat T\). In the other,
take an uncountable regular \(\lambda>|S|\) and test closure by maps
from \(S\).
The equivalence with single generation follows since the smallest
torsion class containing \(S\) is \(\lperp{(S^{\perp_0})}\), by the
torsion-pair identities. Thus \eqref{comparison},
Lemma~\ref{inclusion} and Cox's theorem already give the equivalence
of (1), (5) and (6).

For the implication from (7) to (1) we first make explicit the set
parameters in the passage from structures to graphs. We then construct
the class and the colimits that exclude all nonzero candidates.

\begin{lemma}\label{groups}
If \(\VP\) fails there is a proper class \(\cat G\) of abelian
groups of infinite exponent with \(\Hom(G,H)=0\) for distinct
\(G,H\in\cat G\) and
\(\Hom(G,\Z)=0\) for all \(G\in\cat G\). In the scheme version a
definable counterexample to VP gives such a definable class.
\end{lemma}
\begin{proof}
We use Cox's construction \cite[\S3, pp.~4--5]{Cox}, starting with
the entire class of structures witnessing failure. To avoid a choice
of representatives indexed by the ordinals, we describe a uniform
encoding into directed graphs.

For the fixed language take a set of labels for formulas with specified
lists of free variables and, disjointly, for the natural numbers.
Fix a binary relation on this set whose only endomorphism is the
identity \cite[Theorem~2, pp.~153--154]{VPH}.
For each structure form a colored directed graph as follows.
\begin{itemize}
\item Give the elements and the labels separate colors. For each true
formula instance on an ordered tuple make an instance vertex pointing
to its formula label and to a separate port for each argument. The
port points to its position label and its element. Instances and
ports have two further colors.
\item For each ordered pair in the rigid relation add a vertex pointing
to two new vertices which in turn point to the first and second label,
respectively. These three roles have three further colors.
\end{itemize}
The resulting graph is acyclic. Encode each of its seven colors by
two directed cycles through the vertex, with all other vertices of
the cycles fresh and disjoint. Use the fourteen distinct lengths
from \(20\) to \(33\), two assigned to each color. A closed directed
walk of any of these lengths is a single tour of an attached cycle.
It cannot travel between old vertices, and two tours would have
length at least \(40\). Hence a graph homomorphism sends an old
vertex, common to cycles of its two lengths, to an old vertex of
the same color. Its action on labels preserves the rigid relation
and so fixes all labels. It therefore takes true formula instances
to true instances on the image tuples. This includes inequalities
and negated formulas, so the map on elements is elementary.

Using tagged tuples for vertices gives a uniform construction.
Consequently the resulting graphs form a proper class with no
homomorphisms between distinct members. Apply Prze\'zdziecki's
functor \(G\) with
\[
 \Hom_{\Ab}(GX,GY)\cong
      \Z^{(\Hom_{\mathrm{Graph}}(X,Y))},
\]
the free abelian group on the graph maps
\cite[Definition~3.1, p.~5, and Theorem~3.14, p.~9]{Prz}.
The skeleton of countable graphs and the realizing module with its
action are set parameters. The colimit over the comma category in
that definition can be the canonical quotient of a direct sum.
The images are nonzero by the identity graph maps, and pairwise
Hom-orthogonal, hence distinct. Each has infinite exponent since
its endomorphism group is nonzero and free abelian. A nonzero
homomorphism into \(\Z\) could therefore be composed with a map
from \(\Z\) to a different member nonzero on the image, a
contradiction.
\end{proof}

\begin{proposition}\label{simultaneous}
If \(\VP\) fails, there is a nonzero torsion-free class \(\cat F\)
of abelian groups in which only zero is presentable. For each
uncountable regular \(\lambda\) there is one \(\lambda\)-directed
diagram of inclusions \(S\hookrightarrow S'\) in \(\cat F\), with
\(|S|<\lambda\) at every stage and colimit zero in \(\cat F\), such
that the comparison
\[
 \colim_S^{\Set}\Hom_{\cat F}(P,S)
 \longrightarrow \Hom_{\cat F}\Bigl(P,\colim_S^{\cat F} S\Bigr)
\]
fails to be injective for every nonzero \(P\in\cat F\) of size less
than \(\lambda\).
\end{proposition}

The proof of \cite[Theorem~58.7, p.~2797]{Book} uses subgroups
embedding in two distinct members of \(\cat G\) to test intrinsic
cofibrations. We require embeddings into a proper class of members.
This leaves an embedding available after discarding a set of
exceptional groups at any given rank. Using these subgroups as
cogenerators also gives a way to map every small nonzero \(P\) into the
ambient colimit nontrivially.

\begin{proof}
Fix \(\cat G\) as in Lemma~\ref{groups}. For an abelian group \(B\)
let
\[
 U_B=\{H\in\cat G:B\text{ embeds in }H\}.
\]
The property that \(U_B\) is a proper class passes to subgroups
and is invariant under isomorphism. Put
\[
 \cat R=\{B: U_B\text{ is a proper class}\}\cup\{\Z\},\qquad
 \cat T=\lperp{\cat R},\qquad \cat F=\cat T^{\perp_0}.
\]
In particular \(\Z\in\cat R\subseteq\cat F\).
For \(G\in\cat G\) and \(B\) with \(U_B\) proper, compose any
\(G\to B\) with an embedding \(B\hookrightarrow H\) for some
\(H\in U_B\) distinct from \(G\). The composite vanishes, hence so
does the given map. Since also \(\Hom(G,\Z)=0\), this proves
\(\cat G\subseteq\cat T\). On the other hand, every nonzero
\(P\in\cat F\) has a nonzero map to some \(B\in\cat R\).
Otherwise \(P\in\cat T\) and \(1_P=0\).

Fix an uncountable regular \(\lambda\). Take the set \(A\) of all
abelian group structures on ordinals less than \(\lambda\), and let
\(A'=\{B\in A:U_B\text{ is a proper class}\}\). The union
\[
 E=\bigcup_{B\in A\setminus A'} U_B
\]
is a set by Replacement and Union. Every subgroup \(S\) of size less
than \(\lambda\) of any \(H\in\cat G\setminus E\) therefore has
\(U_S\) proper. Indeed, any copy of \(S\) in \(A\setminus A'\)
would put \(H\) in \(E\).

For each \(B\in A'\) choose \(H_B\in U_B\setminus E\) and an
embedding \(B\hookrightarrow H_B\). Take also \(H_*\in\cat G\setminus E\).
These choices use only Collection and Choice for sets. Form
\[
 K=H_*\oplus\bigoplus_{B\in A'}H_B.
\]
Then \(K\in\cat T\) by closure under sums. Every subgroup \(S\le K\)
of size less than \(\lambda\) belongs to \(\cat F\). In fact each
coordinate projection of \(S\) has image in \(\cat R\), and \(S\)
embeds in the product of those images.

Now let \(0\ne P\in\cat F\) have size less than \(\lambda\).
Choose a nonzero \(f:P\to B\) with \(B\in\cat R\).
If \(U_B\) is proper, then so is \(U_{f(P)}\). Thus \(f(P)\)
is isomorphic to a group \(C\in A'\), giving a nonzero composite
\[
 P\twoheadrightarrow f(P)\cong C\hookrightarrow H_C
 \hookrightarrow K.
\]
For the additional target \(B=\Z\), take \(0\ne n\in f(P)\).
Since \(H_*\) has infinite exponent, there is \(h\in H_*\) with
\(nh\ne0\). Sending \(1\) to \(h\) gives a composite
\(P\to\Z\to H_*\hookrightarrow K\) which is again nonzero.

Use the poset \(J\) of all subgroups of \(K\) of size less than
\(\lambda\), ordered by inclusion. It is \(\lambda\)-directed since
the subgroup generated by fewer than \(\lambda\) such subgroups
still has size less than \(\lambda\). The colimit comparison is
\[
 \colim_{S\in J}^{\Ab} S=K
   \xrightarrow{\ \text{reflection}\ }
 \colim_{S\in J}^{\cat F} S=0,
\]
as every map from \(K\in\cat T\) to a member of \(\cat F\)
vanishes. Each nonzero map \(P\to K\) just constructed factors
through its image, a stage of \(J\). Its class in the directed
colimit of Hom sets is distinct from zero because all transition
maps are inclusions. Both classes map to zero on the right.

Finally, if \(P\in\cat F\) has size at least \(\lambda\), its own
subgroups of size less than \(\lambda\) form a \(\lambda\)-directed
diagram with colimit \(P\) already in \(\cat F\). Its identity
cannot factor through any stage. This excludes every nonzero
\(\lambda\)-presentable object. The case \(\omega\) follows since
\(\omega\)-presentability implies \(\omega_1\)-presentability.
\end{proof}

The definition of \(\cat F\) precedes the choice of \(\lambda\).
For definable \(\cat G\), properness of \(U_B\) says that its members
have unbounded set-theoretic rank, a first-order condition with
the same parameters. No choice of a family of diagrams indexed by
all regular cardinals is needed. This proves (7) implies (1) also
for the schemes and completes Theorem~\ref{main}.

In particular, the same construction applies when weak VP holds
but VP fails, as requested by Hua \cite[p.~5]{Hua}. Weak VP means that
the opposite of the ordinals does not embed fully in directed graphs.
If \(\kappa\) is the first supercompact cardinal, Wilson
\cite[Theorems~1.2 and 1.4, p.~3]{Wilson} gives weak VP and no
supercompact cardinal in the model with sets \(V_\kappa\) and
classes \(V_{\kappa+1}\). Even the VP scheme fails there
\cite[Corollary~5.4, pp.~15--16]{BCMR}. Thus there is a definable
example in its first-order part.

\section{Presentable objects in the two integer classes}

The inclusion \(\cat C\subseteq\cat D\) follows by testing coordinate
projections. Both classes contain \(\Z\) and are closed under subgroups.
The reflection of \(B\) into \(\cat C\) is
\[
 B\longrightarrow B/R(B),\qquad
 R(B)=\bigcap_{f:B\to\Z}\ker f.
\]
Indeed the evaluation map embeds the quotient in a power of \(\Z\),
and every map to such a power kills \(R(B)\). The class \(\cat D\)
is reflective by the torsion-pair construction.

\begin{lemma}\label{retract}
Let \(\cat E=\cat C\) or \(\cat D\). For infinite regular \(\lambda\)
the following are equivalent.
\begin{enumerate}
\item Some nonzero object is \(\lambda\)-presentable in \(\cat E\).
\item \(\Z\) is \(\lambda\)-presentable in \(\cat E\).
\item \(\cat E\) is closed under \(\lambda\)-directed colimits in \(\Ab\).
\end{enumerate}
\end{lemma}
\begin{proof}
Every nonzero member \(B\) of \(\cat D\) has a nonzero map to \(\Z\).
Otherwise \(B\in\lperp{\Z}\) and the identity of \(B\) would vanish.
The image of such a map is infinite cyclic, so the surjection onto
the image splits. Presentability passes to retracts, giving (1)
implies (2). Now \eqref{comparison} gives the equivalence of (2)
and (3), and (2) implies (1).
\end{proof}

We prove the two closure tests together. Below the threshold the
same diagram of products works for both. Above it the key step for
\(\cat D\) is to pass from killing one element by all integral
characters to killing a whole small subgroup.

\begin{proof}[Proof of Theorem~\ref{ranks}]
Suppose first that \(\lambda\) is not \(\omega_1\)-strongly compact.
Choose a proper \(\lambda\)-complete filter \(\mathcal U\) on \(I\)
with no countably complete ultrafilter extension. For
\(\lambda=\omega\) take the cofinite filter on \(\omega\). Ordered by
reverse inclusion, \(\mathcal U\) is \(\lambda\)-directed. Use the
powers \(\Z^F\) for \(F\in\mathcal U\) with restriction maps.
Their ambient colimit is the reduced product used by Bagaria and
Magidor \cite[proof of Theorem~5.3, pp.~1868--1869]{BM},
\[
 Q=\Z^I/\{x:\{i:x_i=0\}\in\mathcal U\}.
\]
Every function on \(F\) extends by zero to \(I\), and precisely the
indicated functions eventually vanish. The constant one survives.

If \(Q\to\Z\) is a character, its composite \(h:\Z^I\to\Z\)
is a finite integral linear combination of limits along countably
complete ultrafilters \(U_1,\dots,U_n\) by Balcerzyk's theorem
\cite[Theorem~6, p.~2002]{BS}. Here the limit is the unique integer
whose fiber belongs to the ultrafilter. For each \(k\) choose
\(F_k\in\mathcal U\setminus U_k\), and let \(F=\bigcap_k F_k\).
Then \(h(x)=h(\mathbf1_F x)=0\), since \(I\setminus F\) belongs to
every \(U_k\). Thus \(Q\in\lperp{\Z}\), so \(Q\notin\cat D\).
The diagram lies in \(\cat C\), proving failure of closure for both.

Now let \(\lambda\) be \(\omega_1\)-strongly compact. For a
\(\lambda\)-directed system \((B_i)\) of torsionless groups with
ambient colimit \(B\), fix \(0\ne x\in B\) and a lift to one stage.
On the tail from that stage every image \(x_i\) is nonzero. Choose
characters \(f_i:B_i\to\Z\) with \(f_i(x_i)\ne0\).
The tail filter there is \(\lambda\)-complete, hence extends to a
countably complete ultrafilter. For \(y\in B\) take the ultrafilter
limit of \(f_i(y_i)\) along the tail from any lift of \(y\).
The value is well defined since two lifts eventually agree. Finite
intersection gives additivity, and the value on \(x\) is nonzero.
Such characters separate the elements of \(B\), proving \(B\in\cat C\).

For \(\cat D\) we give the regular-cardinal argument for the boundedness
theorem of Bagaria and Magidor \cite[proof of Theorem~5.1, p.~1868]{BM},
\cite[Theorem~7, p.~4]{CPT}. Take \(T\in\lperp{\Z}\) and \(x\in T\).
There is a subgroup of size less than \(\lambda\) containing \(x\)
on which every character kills \(x\). Otherwise the preceding
ultrafilter argument applied to all such small subgroups containing
\(x\) produces a character on \(T\) nonzero on \(x\).
Start with \(T_0=\langle x\rangle\). Given \(T_n\), adjoin for every
element of \(T_n\) one such subgroup killing that element, and take
the subgroup \(T_{n+1}\) generated by the union. Regularity and
uncountability keep all these groups and their union \(T_*\) of size
less than \(\lambda\). Each character of \(T_*\) kills every \(T_n\),
so \(T_*\in\lperp{\Z}\).

As \(x\) was arbitrary, \(T\) is a sum of small subgroups with zero
integral dual. The criterion in Section~\ref{torsion} applied to
\(\cat T=\lperp{\Z}\) gives closure of \(\cat D\).

Lemma~\ref{retract} proves the assertion below the threshold.
In the closure case every member smaller than \(\lambda\) remains
\(\lambda\)-presentable by the same presentation argument. Every member
is the \(\lambda\)-directed union of its subgroups smaller than
\(\lambda\), all of them still in the category. For a
\(\lambda\)-presentable member the identity factors through one of
these inclusions, proving the converse size bound. The small groups
form a set up to isomorphism and reflectivity gives cocompleteness.
Finally the filter-extension property passes to larger cardinals, so
if it holds anywhere it holds at a regular successor. Accessibility
in turn forces \(\Z\) to be presentable at some rank.
\end{proof}

If there is no measurable cardinal, take \(I=\lambda\) and the filter
of complements of sets of size less than \(\lambda\) for every
infinite regular \(\lambda\). A countably complete extension would be
nonprincipal. The least cardinal supporting a nonprincipal countably
complete ultrafilter is measurable, since any partition into fewer
pieces must have a large cell by pushing the ultrafilter forward.
Thus the familiar quotients \(\Z^\lambda/\Z^{<\lambda}\), with the
denominator denoting small support, give the failure in the proof.
Compare the reduction of groups in Casacuberta, Scevenels and Smith
\cite[Theorem~6.3]{CSS}, discussed in \cite[p.~27]{BCMR}, and the
integer reflections and quotients used for localizers in
\cite[Theorem~40.15, pp.~2312--2313]{Book}. In particular in \(V=L\)
both categories have only zero presentable at any rank by Scott's
theorem \cite[Theorem~17.1, pp.~285, 287]{Jech}. This gives a negative
instance consistently relative to ZFC. A positive answer for all
definable instances is consistent relative to ZFC with the VP scheme.

\medskip
\noindent\textit{References to papers with arXiv links use the page
and theorem numbers of the indicated arXiv versions.}

\end{document}